\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\hypersetup{pdftitle={Optimal recovery and quadrature with unequal errors and corrupted samples},pdfauthor={Eren Ercan}}
\numberwithin{equation}{section}

\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\microtypesetup{expansion=false}
\allowdisplaybreaks[2]

\definecolor{sea}{HTML}{075E76}
\definecolor{rust}{HTML}{A33D21}
\definecolor{mist}{HTML}{E8F2F3}
\definecolor{ash}{HTML}{46525E}
\tikzset{flow/.style={-{Stealth[length=2mm]},thick,sea},hot/.style={very thick,rust},cool/.style={very thick,sea},
pt/.style={circle,fill=sea,inner sep=2.2pt},markpt/.style={circle,fill=rust,inner sep=2.3pt},
tag/.style={draw=sea,fill=mist,rounded corners=2pt,inner sep=4pt},every node/.style={font=\small}}
\title[Optimal quadrature with corrupted samples]{Optimal recovery and quadrature with unequal errors and corrupted samples}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{1 January 2027, revised 2 January 2027}
\subjclass[2020]{Primary 41A55, 65D30}
\keywords{optimal recovery, deterministic noise, sampling design, quadrature, Lipschitz continuity, adversarial errors, erasures, robust quadrature}
\begin{document}
\begin{abstract}
For integration on an interval with unequal error bounds and up to $b$ arbitrary corruptions we determine the minimax radius for any fixed design by deleting $2b$ sensors. For Lipschitz functions with a common error bound, optimal placement is a polynomial-size convex program. A mixture of worst deletion patterns certifies optimality. Without gross errors one cutoff construction simultaneously minimizes every integrated increasing convex reconstruction loss for a general modulus.
\end{abstract}
\maketitle
\vspace{-1.45em}
\tableofcontents
\vspace{-1.65em}
\begin{center}
\small
\renewcommand{\arraystretch}{1.06}
\begin{tabularx}{\linewidth}{@{}lXr@{}}
\toprule
\textbf{Result}&\textbf{Scope}&\textbf{Proof}\\
\midrule
\hyperref[thm:C]{Theorem C} & Sharp quadrature radius by deleting twice the corruption budget & \hyperref[pf:C]{p.~\pageref*{pf:C}}\\
\hyperref[thm:D]{Theorem D} & Polynomial convex design and a matching certificate & \hyperref[pf:D]{p.~\pageref*{pf:D}}\\
\hyperref[thm:A]{Theorem A} & One placement attains a simultaneous error envelope & \hyperref[pf:A]{p.~\pageref*{pf:A}}\\
\hyperref[thm:B]{Theorem B} & Rigidity, adaptive lower bounds and optimal quadrature & \hyperref[pf:B]{p.~\pageref*{pf:B}}\\
\bottomrule
\end{tabularx}
\end{center}
\section{Introduction}
Noisy sensors give error envelopes \cite[Theorem~4]{b}. With gross errors two explanations may discard different sensors.
\begingroup
\setlength{\intextsep}{8pt}
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[line cap=round,line join=round]
\draw[->](0,0)--(11,0) node[right]{$x$};
\draw[->](0,0)--(0,3.5);
\draw[cool] (0,3)--(3,0)--(6,3)--(7,2)--(8,3)--(9,2)--(10,3);
\draw[hot,dashed](0,3)--(10.5,3) node[right]{$h$};
\draw[ash,dashed](0,2.5)--(10.6,2.5) node[right]{$t$};
\foreach \x/\y in {3/0,7/2,9/2} \node[markpt] at(\x,\y){};
\foreach \x/\y in {0.5/5.5,6.5/7.5,8.5/9.5} \draw[hot] (\x,2.5)--(\y,2.5);
\foreach \x/\y in {0/6,6/8,8/10}
 \draw[decorate,decoration={brace,mirror,amplitude=4pt}] (\x,-.18)--(\y,-.18) node[midway,below=5pt]{$\pgfmathparse{\y-\x}\pgfmathprintnumber{\pgfmathresult}$};
\end{tikzpicture}
\caption{Unit slope, errors $0,2,2$. The red intervals first tile the domain at height three.}\label{fig:key}
\end{figure}
\endgroup
\section{Packing all sublevels}
On $[0,L]$, $L>0$, let $|f(x)-f(y)|\le\omega(|x-y|)$ with $\omega$ continuous, strictly increasing, unbounded and subadditive on $[0,\infty)$, $\omega(0)=0$. Sensor $i$ returns $y_i$ with $|y_i-f(x_i)|\le e_i$, $e_i\ge0$. Use each of $n\ge1$ sensors once.

Set $r_i(t)=\omega^{-1}((t-e_i)_+)$ and let $h$ solve $2\sum_i r_i(h)=L$. The left side is continuous and strictly increasing above the smallest error. Tile the interval by lengths $2r_i(h)$ in any order, placing each active sensor at its midpoint. Zero-length cells can be discarded.
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:A}
Write $U(x)=\min_i(e_i+\omega(|x-x_i|))$. For every placement,
\[
 |\{x:U(x)>t\}|\ge \left(L-2\sum_i r_i(t)\right)_+\qquad(t\ge0).
\]
The tiling attains equality for every $t$. For any finite nondecreasing convex $\Phi$ on $[0,\infty)$ the minimax value of $\int_0^L \Phi(|\hat f-f|)\,dx$ over deterministic adaptive designs is
\[
 2\sum_i\int_0^{r_i(h)}\Phi(e_i+\omega(s))\,ds.
\]
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:A}
The sublevel set is a union of clipped intervals of radii $r_i(t)$ up to null sets. Their total length bounds its measure. In the tiling, for $t<h$ each lies in its own cell and for $t\ge h$ they cover. Equality of these distributions gives the displayed cost for the function taking the corresponding sensor value on each cell, as an upper bound. If a continuous estimate in the original class is required, average the upper and lower envelopes~\cite{a} $\min_i(y_i+e_i+\omega(|x-x_i|))$ and $\max_i(y_i-e_i-\omega(|x-x_i|))$. Their half-gap is at most $U$.

Answer all queries of any adaptive rule by zero. Subadditivity shows that $U$ has the prescribed modulus, and both $U$ and $-U$ yield the same transcript. By convexity and symmetry their average loss against any estimate is at least $\int\Phi(U)$. The sublevel inequality now proves optimality.
\end{proof}

\section{Integration and equality}
\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:B}
For absolute error in estimating $\int_0^L f$, the minimax value is the expression in Theorem A with $\Phi(s)=s$. On the zero transcript of every optimal rule, the positive-radius intervals at height $h$ tile the domain. For $\omega(s)=Ks$ the value is $\sum_{e_i<h}(h^2-e_i^2)/K$.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:B}
Use the weighted sum of readings with weights the cell lengths. For the lower bound the two feasible integrals are $\pm\int U$. Equality therefore forces equality of the tail lengths almost everywhere by integration in $t$. The lengths vary continuously with $t$, since only finitely many interval endpoints move. At $h$ the available lengths sum to $L$, so neither clipping nor overlap of positive length is possible. Direct integration gives the last formula.
\end{proof}

\section{Competing explanations of one transcript}
Fix the sites in advance. Of the $n$ returned readings at most $b$ may be arbitrary, with all remaining readings respecting their individual error bounds. For $I\subseteq[n]$ put $U_I(x)=\min_{i\in I}(e_i+\omega(|x-x_i|))$.

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:C}
For $n>2b$ the minimax absolute quadrature error is
\[
 \max_{|I|=n-2b}\int_0^L U_I(x)\,dx .
\]
For $n\le2b$ it is infinite. A minimax rule takes the midpoint of the extreme compatible integrals.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:C}
Two candidate functions consistent with the same data have at least $n-2b$ good sensors in common. Using one such sensor at a time bounds half their pointwise difference by $U_I$. On each possible set of good sensors, the upper and lower envelopes in Theorem A are compatible if any function is, since they bracket it and meet the error bands there. Thus finitely many pairs of integrals suffice to find both endpoints.

Conversely choose a maximizing $I$ and compare $U_I,-U_I$. Use zero readings on $I$. Split the complement equally, reporting the positive function on one half and the negative one on the other. Each function is feasible and their integral separation is twice the claimed radius. If $n\le2b$ split all indices into groups of size at most $b$ and use arbitrarily large opposite constants.
\end{proof}

\section{Optimal placement without enumerating attacks}
Take $\omega(t)=Kt$, $K>0$, common $e_i=e$, and $m=n-2b>0$. Relabel sites in increasing order with ties allowed. For $I=(i_1<\cdots<i_m)$ define
\[
 C_I=2x_{i_1}^2+\sum_{j<m}(x_{i_{j+1}}-x_{i_j})^2+2(L-x_{i_m})^2 .
\]

\Needspace{6\baselineskip}\begin{maintheorem}\label{thm:D}
The optimum is $eL+(K/4)\min_x\max_I C_I$. The minimum has a convex quadratic epigraph formulation with $O(mn^2)$ constraints. At any optimum there is a distribution on at most $n+1$ maximizing paths such that the same design minimizes their average quadratic. Reflection-symmetric optimal designs exist.
\end{maintheorem}
\begin{proof}\phantomsection\label{pf:D}
Integrate distance to the nearest surviving site. Each end contributes half its squared length and each interior gap one quarter. To dominate all path costs choose variables $z_{ji}$ at the possible positions $j\le i\le n-m+j$ and impose
\[
 z_{1i}\ge2x_i^2,\qquad
 z_{j+1,h}\ge z_{ji}+(x_h-x_i)^2\quad(h>i),
 \qquad t\ge z_{mi}+2(L-x_i)^2 .
\]
Use only valid states. Minimize $t$ under these constraints and $0\le x_1\le\cdots\le x_n\le L$. Recursion by longest paths gives feasible potentials at the true maximum. Each constraint is convex and no attack is omitted. Averaging an optimum with its reflection preserves optimality by convexity.

For the certificate, take the convex hull of the gradients of all active paths at an optimum. It meets the cone of vectors nonnegative on every feasible direction. Otherwise strict separation of this compact hull from that closed cone gives a feasible direction with all active derivatives negative, using the bipolar theorem for the polyhedral cone of feasible directions. The finitely many other costs have strict slack, a contradiction. Write the intersection vector as a convex combination of at most $n+1$ gradients by affine dependence elimination. The first-order inequality for their average quadratic proves the claim, and conversely this average gives a matching lower bound for every design.
\end{proof}

For $n=4$, $b=1$, $L=1$, two sites survive in the comparison. By symmetry take sites $a,u,1-u,1-a$ with $0\le a\le u\le1/2$. For the leftmost and middle pairs we obtain respectively
\[
 2a^2+(u-a)^2+2(1-u)^2\ge \tfrac23 u^2+2(1-u)^2,
 \qquad 4u^2+(1-2u)^2 .
\]
The first lower bound decreases on the interval and the second increases after $1/4$. They meet at $u=\sqrt3/4$. Put $a=u/3$. Then the leftmost pair attains its bound, and the outer pair costs $4a^2+(1-2a)^2$ which is smaller. The pair $a,1-u$ costs $(1-2u)(1+2a)$ less than the leftmost pair. Reflection exhausts the cases. Thus the optimal largest path cost is $5/2-\sqrt3$.
\Needspace{6\baselineskip}\section{Questions}
What is the limiting empirical density and optimal error when $b/n$ tends to a fixed number strictly between zero and one half? Can deterministic adaptive sampling reduce the corrupted-data radius below the best fixed design?

\end{document}